\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.94in,vmargin=0.80in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdftrailerid{}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Pf}{\mathsf P}
\newcommand{\Qf}{\mathsf Q}
\newcommand{\archive}{Boole's Difference Equation on the Integers and the Discrete Bessel Function of the Second Kind.zip}
\title[Boole's equation and discrete Bessel functions]{Boole's Difference Equation on the Integers and\\ the Discrete Bessel Function of the Second Kind}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{31 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25818364}{10.5281/zenodo.25818364}}
\IfFileExists{\archive}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archive} >>} file {\archive}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archive) /UF (\archive) /Desc (Lean sources, numerical checks and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archive) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
The discrete Bessel equations of Bohner, Cuchta and Slav\'ik admit elementary second solutions built from the associated Legendre and Ferrers functions of the second kind. We give their initial values and continuous limits. The second solutions satisfy every row from $t=2$ onwards, but each has a nonzero residual at $t=1$. This distinction matters in an equation studied by George Boole in 1844. Its factorial substitution carries the Bessel recurrence to the interior and leaves two boundary rows. On the full integer lattice Boole's multiplied equation has three free constants for $q\ne0,\pm1$, or four when $a$ is a positive odd integer. For a class of equations of arbitrary order we prove that a normalized Mellin integral identifies the differential solution space with the difference solution space on a sufficiently negative integer tail. The modified pair gives a Green function for the unique bounded solution with prescribed left value and bounded forcing. The oscillatory pair gives two solutions of the discrete wave equation, the second with unbounded initial data. For backward differences, a pole at the boundary explains why a solution of finite support replaces the second-kind solution.
\end{abstract}
\maketitle

\section{Introduction}
In his memoir \emph{On a General Method in Analysis}, Boole considered the equation
\begin{equation}\label{boole}
 x(x-a)u(x)-(2x-a-1)x\,u(x-1)+(1-q^2)x(x-1)u(x-2)=0
\end{equation}
and proposed series of factorials $\fall xm=x(x-1)\cdots(x-m+1)$ \cite[p.~277, (99)]{B44}. Throughout we retain the multiplier $x$ in (99). Removing it would change the row at the origin. With $\rho u(x)=xu(x-1)$ and $\pi u(x)=x(u(x)-u(x-1))$ it reads
\begin{equation}\label{op}
 \pi(\pi-a)u=q^2\rho^2u .
\end{equation}
Since $\pi\fall xm=m\fall xm$ and $\rho\fall xm=\fall x{m+1}$, a series $\sum u_m\fall xm$ solves it when $m(m-a)u_m=q^2u_{m-2}$, exactly as $\sum u_mx^m$ solves $D(D-a)y=q^2x^2y$ with $D=x\,d/dx$. For $q\ne0$, the solutions on a fixed branch away from zero are $x^{a/2}$ times modified Bessel functions of order $a/2$ in $qx$. Boole assigned one arbitrary constant to each of the roots $0$ and $a$. That count is wrong for even $a>0$, and a companion paper follows its history \cite{H}.

Here we ask what the equation has in place of the lost constant. Taken on all of $\Z$, it has three constants or four, although its order is two (Theorem~\ref{three}). On the negative integers the analogy with the differential equation is exact, on a sufficiently negative tail for \eqref{boole} when $|\Re q|<1$, and for a class of equations of any order (Theorem~\ref{transfer}). Theorem~\ref{closed} gives both solutions there in closed form and shows where Boole's lost series goes.

The question also bears on recent work. For $a=2n$ and $q^2=-1$, a shift and a factorial factor relate the interior rows of \eqref{op} to the Bessel difference equation proposed by Bohner and Cuchta in 2017 \cite{BC}. Slav\'ik introduced a parameter $c$ and the pair $J_n^c$, $I_n^c$ \cite{S}, and Ba\v{s}i\'c, Smajlovi\'c and \v{S}abanac treated the version with backward differences and applied these functions to the wave equation \cite{BSS}. All are functions of the first kind. We identify the equation with a classical recurrence for Legendre functions (Theorem~\ref{legendre}), and the functions of the second kind follow (Theorems~\ref{second} and~\ref{start}). Section~\ref{pair} uses their Casoratians to solve a forced equation and their order relations to construct waves. Section~\ref{back} describes a different boundary obstruction for backward differences.

\section{Constants on the integers}
Let $L=f_0(\pi)+f_1(\pi)\rho+\cdots+f_s(\pi)\rho^s$ with polynomials $f_j$ and $f_0\ne0$. Expanding in shifts gives $Lu(x)=\sum_{i=0}^Rp_i(x)u(x-i)$ with polynomials $p_i$ and $p_R\neq0$. Here $p_0=f_0$, because only $f_0(\pi)$ contributes to the coefficient of $u(x)$ and the unshifted part of $\pi^i$ is $x^i$. We call $R$ the order.

\begin{thm}\label{split}
On $\Z$ the solutions of $Lu=0$ form the direct sum of those supported on $x\ge0$ and those supported on $x<0$. Let $N$ be the number of distinct nonnegative integral roots of $f_0$, and $M$ the number of negative integral roots of $p_R$.
\begin{enumerate}
\item[(a)] The first space has dimension $0$ if $N=0$, and between $1$ and $N$ if $N\ge1$.
\item[(b)] The second has dimension between $R$ and $R+M$. In particular it is $R$ if $p_R$ has no negative integral root.
\end{enumerate}
\end{thm}
\begin{proof}
For $j\ge1$ we have $\rho^ju(x)=\fall xj\,u(x-j)$, and the factor vanishes for $0\le x<j$. Since $\pi=x-\rho$, it follows that $Lu(x)$ involves only values at nonnegative integers when $x\ge0$. When $x<0$ it involves only values at negative integers. This is the splitting.

(a) For $x\ge0$ the equation determines $u(x)$ from earlier values unless $f_0(x)=0$. A solution that vanishes at the $N$ roots is therefore zero, so the dimension is at most $N$. If $N\ge1$, a solution that vanishes before the largest root may take any value there and continues uniquely.

(b) Put $y_s=u(-s)$ for $s\ge1$. The equation at $x=-s$ determines $y_{s+R}$ from $y_s,\ldots,y_{s+R-1}$ unless $p_R(-s)=0$. A solution is thus fixed by $y_1,\ldots,y_R$ and the values $y_{s+R}$ at the $M$ exceptional $s$, and these $R+M$ numbers are subject only to the $M$ equations at the exceptional points.
\end{proof}

\begin{thm}\label{three}
Let $a\in\C$ and $q\in\C\setminus\{0,1,-1\}$. The solutions of \eqref{boole} on $\Z$ form a space of dimension four if $a$ is a positive odd integer, and of dimension three otherwise. Two of the constants belong to the negative integers.
\end{thm}
\begin{proof}
Here $R=2$ and $p_2(x)=(1-q^2)x(x-1)$ has no negative root, so the negative side contributes $2$. On $x\ge0$ write $u(x)=\sum_{m\ge0}u_m\fall xm$, which is possible for every function, since the sum terminates and $\fall xm$ vanishes for $x<m$. The equation becomes $m(m-a)u_m=q^2u_{m-2}$ for $m\ge0$, with $u_m=0$ for $m<0$. If $a$ is not a positive integer, all coefficients follow from $u_0$, which is free. If $a$ is odd and positive, $u_0$ is free and determines the even coefficients, the odd coefficients below $a$ vanish, and $u_a$ is free. If $a$ is even and positive, row $a$ gives $u_{a-2}=0$, the earlier even rows carry this down to $u_0=0$, and only $u_a$ is free.
\end{proof}

For distinct nonnegative integral roots $0,a$, Boole assigns two constants to the factorial series. This concerns only the nonnegative side. For $q=\pm1$ and $a\ge0$ the order drops to one and one constant is lost on the negative side.

The dimension $d$ in Theorem~\ref{split}(a) can be read from a finite matrix. For $u=\sum u_m\fall xm$ on $x\ge0$ the equation $Lu=0$ becomes the system of rows
\begin{equation}\label{rows}
 f_0(m)u_m+f_1(m)u_{m-1}+\cdots+f_s(m)u_{m-s}=0\qquad(m\ge0).
\end{equation}
Let $r_1<\cdots<r_N$ be the nonnegative integral roots of $f_0$. For each $c\in\C^N$ there is exactly one sequence with $u_{r_i}=c_i$ that satisfies all rows except perhaps rows $r_1,\ldots,r_N$. The left side of row $r_i$ is then $\sum_kC_{ik}c_k$ with a strictly lower triangular matrix $C$, and $d=N-\operatorname{rank}C$.

\begin{thm}\label{generic}
Every strictly lower triangular matrix is the matrix $C$ of some equation. If $f_0$ and $s\ge1$ are fixed, with $N\ge1$, and $f_1,\ldots,f_s$ range over the polynomials of degree at most a given bound, then $d=1$ outside a proper algebraic subset of the space of coefficients.
\end{thm}
\begin{proof}
For $f_0(m)=\fall mN$ the roots are $0,\ldots,N-1$ and row $m<N$ is $\sum_{j\ge1}f_j(m)u_{m-j}=0$. Interpolation supplies $f_1,\ldots,f_{N-1}$ for which $f_j(m)$ is the prescribed entry in the row of the root $m$ and the column of the root $m-j$.

For the second statement delete the first row and last column of $C$. The remaining minor is a polynomial in the coefficients of $f_1,\ldots,f_s$. For $f_1=1$ and $f_2=\cdots=f_s=0$ each row involves only its predecessor, so $C$ is zero off the first subdiagonal, where its entries are not zero, and the minor does not vanish. Where it does not vanish, $\operatorname{rank}C=N-1$.
\end{proof}

\section{From differential equations to the negative integers}
For a function $y$ on $(-\infty,0)$ put
\begin{equation}\label{T}
 (Ty)(x)=\frac1{\Gamma(-x)}\int_0^\infty t^{-x-1}e^{-t}\,y(-t)\,dt\qquad(x<0).
\end{equation}
Where the integrals converge and the boundary terms vanish,
\begin{equation}\label{inter}
 T(xy)=\rho\,Ty,\qquad T(Dy)=\pi\,Ty,\qquad D=x\,\frac d{dx}.
\end{equation}
The first identity follows from $x/\Gamma(1-x)=-1/\Gamma(-x)$. For the second, integration by parts of $\int t^{-x}e^{-t}\frac{d}{dt}y(-t)\,dt$ yields $x\,Ty-T(xy)=(x-\rho)Ty$. Solving difference equations by integrals of this kind goes back to Laplace. What we need is that nothing is lost.

\begin{thm}\label{transfer}
Let $X$ denote a positive integer. Let $f_0$ be monic of degree $n\ge1$, let $\deg f_j\le n-j$ for $1\le j\le n$ and $f_j=0$ for $j>n$, and let $a_j$ be the coefficient of $m^{n-j}$ in $f_j$. Suppose that
\[
 \lambda^n+a_1\lambda^{n-1}+\cdots+a_n=0\quad\Longrightarrow\quad \operatorname{Re}\lambda>-1.
\] Then for all large $X$ the map $T$ is an isomorphism from the solutions on $(-\infty,0)$ of
\begin{equation}\label{ode}
 f_0(D)y+f_1(D)(xy)+\cdots+f_n(D)(x^ny)=0
\end{equation}
onto the solutions of $f_0(\pi)u+f_1(\pi)\rho u+\cdots+f_n(\pi)\rho^nu=0$ on the integers $x\le-X$. Both spaces have dimension $n$, whatever the roots of $f_0$.
\end{thm}
\begin{proof}
Written in powers of $d/dx$ and divided by $x^n$, equation \eqref{ode} becomes $y^{(n)}+\sum_{i<n}b_i(x)y^{(i)}=0$, where each $b_i$ is a polynomial in $1/x$ with constant term $a_{n-i}$. Its solutions on $(-\infty,0)$ form a space of dimension $n$. Here are uniform estimates for the whole solution space. Set $t=-x$, $Y(t)=y(-t)$ and $U=(Y,Y',\ldots,Y^{(n-1)})^{\mathsf T}$. Near zero use the vector $V$ of the first $n$ Euler derivatives, starting with $Y$. Since the leading Euler coefficient is one, $tV'=H(t)V$ with $H$ polynomial. On $0<t\le1$ let $\|H\|\le M$. In the variable $-\log t$, Gronwall's inequality gives $\|V(t)\|\le\|V(1)\|t^{-M}$. The equation bounds the next Euler derivative by the same power. Thus every Euler derivative of $t^jY$ used in the calculation is $O(t^{j-M})$ there.

At infinity $U'=(A+E(t))U$, with $E(t)=O(t^{-1})$ and eigenvalues of $A$ the negatives of the stated characteristic roots. Choose $\max(0,\max\Re\sigma(A))<\beta<\kappa<1$. Jordan form gives $\|\exp(Ar)\|\le C e^{\beta r}$ for $r\ge0$. Choose $T_0$ with $C\|E(t)\|\le\kappa-\beta$ for $t\ge T_0$. Variation of constants gives, for $F(t)=e^{-\beta(t-T_0)}\|U(t)\|$,
\[
 F(t)\le C\|U(T_0)\|+(\kappa-\beta)\int_{T_0}^t F(v)\,dv .
\]
Gronwall gives $U=O(e^{\kappa t})$, and the differential equation controls $Y^{(n)}$ as well. Polynomial factors are harmless against $e^{-(1-\kappa)t}$. Consequently every integer $X>M$ suffices for convergence and the boundary terms in the repeated applications of \eqref{inter}. These bounds depend on the equation, with only the multiplicative constants depending on the solution.

If $Ty$ vanishes at all integers $x\le-X$, then all moments of $t^{X-1}e^{-t}y(-t)$ vanish. This function is integrable and decays exponentially, so its extension by zero to the negative half-line has Fourier transform holomorphic on $|\Im z|<1-\kappa$. Every derivative at zero vanishes. The identity theorem and uniqueness of the Fourier transform on $L^1$ give vanishing almost everywhere, hence everywhere on $t>0$ by continuity. Therefore $y=0$, and $T$ is injective.

The difference equation involves $u(x),\ldots,u(x-n)$. The coefficient of $u(x-n)$ is a polynomial in $x$ whose term in $x^n$ has the coefficient $\sum_{j}a_j(-1)^{n-j}$ with $a_0=1$, the value at $\lambda=-1$ of the polynomial in the hypothesis. It is not zero, so after increasing $X$ past the last exceptional negative row, each solution on $x\le-X$ is determined by $n$ consecutive values, which may be chosen at will. The space of solutions has dimension $n$, and $T$ is onto.
\end{proof}

The transform sends $(-x)^\alpha$ to $\Gamma(\alpha-x)/\Gamma(-x)$, and differentiation with respect to $\alpha$ turns the logarithms that accompany equal or integrally separated roots into digamma functions. Boole ended the section of his memoir by doubting that equations with equal or imaginary factors admit a theory like that of differential equations \cite[p.~278]{B44}. Under the hypothesis of the theorem they do, on the negative integers.

\begin{thm}\label{closed}
Let $h\ge0$ be real, $a=2h$ and $0<q<1$. The transforms $\mathcal I$ and $\mathcal K$ of $(-x)^hI_h(-qx)$ and $(-x)^hK_h(-qx)$ form a basis of the solutions of \eqref{boole} on the negative integers. For $s=-x\ge1$,
\begin{align}
 \mathcal I(-s)&=\frac{(q/2)^h}{\Gamma(h+1)}\,\frac{\Gamma(s+a)}{\Gamma(s)}\;{}_2F_1\Bigl(\frac{s+a}2,\frac{s+a+1}2;h+1;q^2\Bigr),\label{Iform}\\
 \mathcal K(-s)&=\frac{\sqrt\pi\,(2q)^h}{(1+q)^{s+a}}\,\frac{\Gamma(s+a)}{\Gamma(s+h+\frac12)}\;{}_2F_1\Bigl(s+a,h+\frac12;s+h+\frac12;\frac{1-q}{1+q}\Bigr),\label{Kform}
\end{align}
and
\begin{equation}\label{cas}
 \mathcal I(-s)\mathcal K(-s-1)-\mathcal I(-s-1)\mathcal K(-s)=-\frac{\Gamma(s+a)}{s!\,(1-q^2)^{s+h+1/2}} .
\end{equation}
Let $h$ be a positive integer. The right side of \eqref{Kform}, continued to $s=-x$, is finite at $x=0,1,\ldots,a-1$, where
\begin{equation}\label{lost}
 \mathcal K(x)=2^{h-1}(h-1)!\,q^{-h}\sum_{k=0}^{h-1}\frac{q^{2k}\,\fall x{2k}}{\prod_{i=1}^k2i(2i-a)},
\end{equation}
and it has a simple pole at every integer $x\ge a$.
\end{thm}
\begin{proof}
Near $t=0$ the functions $t^hI_h(qt)$ and $t^hK_h(qt)$ are bounded, up to a logarithm when $h=0$, and $q<1$ gives convergence at infinity. For either solution $y$, both $t^s e^{-t}y(-t)$ and $t^s e^{-t}(Dy)(-t)$ vanish at zero already for $s=1$. Indeed the small-argument expansions give bounded Euler derivatives of first order even for $h=0$, when $tK_0(qt)=O(t|\log t|)$ and $t^2 K_0'(qt)=O(t)$ \cite[10.29--10.31]{DLMF}. So the transforms exist for every $s\ge1$ and solve \eqref{boole} on the negative integers. Termwise integration of the series of $I_h$ gives \eqref{Iform}. Formula \eqref{Kform} is the tabulated Laplace integral of $t^{\mu-1}K_\nu(qt)$ with $\mu=s+h$ and $\nu=h$ \cite[6.621.3]{GR}.

Let $W_s$ be the left side of \eqref{cas}. Equation \eqref{boole} at $x=-s$ gives $(1-q^2)(s+1)W_{s+1}=(s+a)W_s$, so that $W_s=\omega\,\Gamma(s+a)/(s!\,(1-q^2)^s)$ with $\omega$ independent of $s$. For the following estimates use the large-argument expansions of $I_h,K_h$ \cite[10.40.1--2]{DLMF}. Above fixed large $T$ their relative errors are $O(1/t)$, so integration against the gamma weight gives relative error $O(1/s)$ by the gamma recurrence. Below $T$ the unnormalized integrals are $O_T(T^s)$, negligible by Stirling's formula. Thus
\[
 \mathcal I(-s)\sim\frac{\Gamma(s+h-\frac12)}{\Gamma(s)\sqrt{2\pi q}\,(1-q)^{s+h-1/2}},\qquad
 \mathcal K(-s)\sim\sqrt{\frac{\pi}{2q}}\,\frac{\Gamma(s+h-\frac12)}{\Gamma(s)(1+q)^{s+h-1/2}} .
\]
Hence $W_s\sim-s^{a-1}(1-q^2)^{-s-h-1/2}$, which fixes $\omega=-(1-q^2)^{-h-1/2}$. In particular $W_s\ne0$, and by Theorem~\ref{three} the two transforms form a basis.

For the last part insert the expansion
\[
 t^hK_h(qt)=\frac12\Bigl(\frac q2\Bigr)^{-h}\sum_{k=0}^{h-1}\frac{(h-k-1)!}{k!}\Bigl(-\frac{q^2t^2}4\Bigr)^k+(-1)^{h+1}\log\Bigl(\frac{qt}2\Bigr)t^hI_h(qt)+t^{a}g(t^2)
\]
with $g$ entire. A term $t^\alpha$ contributes $\Gamma(s+\alpha)/\Gamma(s)$ and a term $t^\alpha\log t$ contributes $\Gamma'(s+\alpha)/\Gamma(s)$. For clarity, the coefficients in the analytic remainder at degree $2k+2h$ are bounded by a constant times $(1+\log(k+2))(q/2)^{2k}/(k!(k+h)!)$ by \cite[10.31.1]{DLMF}. On compact sets avoiding the poles, Stirling's formula therefore bounds the transformed terms, including the digamma factor, by $O((1+k)^A q^{2k})$ for some $A$. The same bound with real exponents and an extra logarithmic factor justifies absolute integration in the original half-plane. This proves local uniform convergence and the continuation used below. Let $s\to-x$ with $0\le x<a$. The terms of the last two parts have $\alpha\ge a>x$, so $\Gamma(s+\alpha)$ and its derivative stay finite while $1/\Gamma(s)\to0$, and these terms vanish. The first sum gives \eqref{lost}, since $\Gamma(s+2k)/\Gamma(s)\to\fall x{2k}$ and $\prod_{i\le k}2i(2i-a)=(-4)^kk!\,(h-1)!/(h-k-1)!$. For $x\ge a$ the logarithmic terms with $\alpha\le x$ have a double pole in $\Gamma'(s+\alpha)$ against the simple zero of $1/\Gamma(s)$. Together they give a simple pole whose residue in $x$ is $(-1)^{h+1}\sum_\alpha i_\alpha\fall x\alpha$, where $t^hI_h(qt)=\sum i_\alpha t^\alpha$. The numbers $i_\alpha$ are positive, so the residue is not zero.
\end{proof}

The sum in \eqref{lost} is the beginning of the series that Boole attached to his first constant, cut off before the term whose denominator vanishes. That series is the trace on $0\le x<a$ of the second solution $\mathcal K$, and the pole at $x=a$ records the obstruction. This statement refers to this particular meromorphic continuation. Values on the negative integers alone cannot specify a continuation. The coefficient equation independently forbids continuation as a solution with this nonzero initial value.

\section{The equation of Legendre functions}
Let $n\ge0$ be an integer. For $a=2n$ the substitution $u=\rho^nv$, that is $u(x)=\fall xn\,v(x-n)$, reduces the rows at $x=n+t$, $t\ge2$, to the corresponding rows of $(\pi^2-n^2)v=q^2\rho^2v$, or
\begin{equation}\label{slavik}
 (t^2-n^2)v(t)-t(2t-1)v(t-1)+(1-q^2)t(t-1)v(t-2)=0 .
\end{equation}
With $q^2=-1$ this is the equation of Bohner and Cuchta. With $q^2=-c^2$ and $q^2=c^2$ it is Slav\'ik's, who imposes it for $t\ge2$ and solves it by
\[
 J_n^c(t),\ I_n^c(t)=\frac{(c/2)^n\fall tn}{n!}\;{}_2F_1\Bigl(\frac{n-t}2,\frac{n-t+1}2;n+1;\mp c^2\Bigr),
\]
with the upper sign for $J$ \cite[(1.7), Def.~2.1]{S}.

\begin{thm}\label{legendre}
Let $w^2=1-q^2\ne0$ and $z=1/w$. A function
\[
 v(t)=\frac{t!}{(t+n)!}\,w^t\,G(t)
\]
satisfies \eqref{slavik} at $t\ge2$ if and only if
\begin{equation}\label{legrec}
 (t-n)G(t)-(2t-1)z\,G(t-1)+(t+n-1)G(t-2)=0 ,
\end{equation}
which is the recurrence in the degree $t$ satisfied by the associated Legendre functions $P_t^n(z)$ and $Q_t^n(z)$ of order $n$, and by the Ferrers functions $\Pf_t^n(z)$ and $\Qf_t^n(z)$.
\end{thm}
\begin{proof}
Insert $v$ into \eqref{slavik} and multiply by $(t+n)!/(t!\,(t+n)\,w^t)$. The first term becomes $(t-n)G(t)$. In the second, $\frac{(t-1)!}{(t+n-1)!}\cdot\frac{t\,(t+n)!}{t!\,(t+n)}=1$, which leaves $-(2t-1)w^{-1}G(t-1)$. In the third, $w^2\cdot w^{-2}=1$ and the factorials leave $(t+n-1)G(t-2)$. The recurrence is \cite[14.10.3]{DLMF} with the degree $t-2$.
\end{proof}

Directly putting $u(x)=w^xG(x-n)$ in Boole's equation gives the left side of \eqref{legrec} multiplied by $xw^x$, at $t=x-n$. Thus this identification holds at $x\ne0$. At $x=0$ Boole's equation is empty. The factorial substitution has additional boundary effects, considered below.

For the functions of the first kind the connection is known: with $w=\sqrt{1-c^2}$ and $0<c<1$ one has $I_n^c(t)=\frac{t!}{(t+n)!}w^tP_t^n(1/w)$, and an expression for $J_n^c$ in Legendre functions is used in \cite{BSS}.

\section{Discrete Bessel functions of the second kind}
Let $n\ge0$ be an integer. For $0<c<1$ and $w=\sqrt{1-c^2}$ define
\begin{equation}\label{Kdef}
 K_n^c(t)=(-1)^n\frac{t!}{(t+n)!}\,w^t\,Q_t^n(1/w)\qquad(t=0,1,2,\ldots),
\end{equation}
and for $c>0$ and $w=\sqrt{1+c^2}$ define
\begin{equation}\label{Ydef}
 Y_n^c(t)=-\frac2\pi(-1)^n\frac{t!}{(t+n)!}\,w^t\,\Qf_t^n(1/w)\qquad(t=0,1,2,\ldots).
\end{equation}
For integral $t\ge0$ these are elementary. They come from $Q_0(z)=\frac12\log\frac{z+1}{z-1}$ and $\Qf_0(z)=\frac12\log\frac{1+z}{1-z}$, from $Q_1=zQ_0-1$ in both cases, from the recurrence in the degree, and from
\[
 Q_t^n(z)=(z^2-1)^{n/2}\frac{d^n}{dz^n}Q_t(z),\qquad \Qf_t^n(z)=(-1)^n(1-z^2)^{n/2}\frac{d^n}{dz^n}\Qf_t(z).
\]

\begin{thm}\label{second}
For $0<c<1$ the functions $I_n^c$ and $K_n^c$ form a basis of the solutions of
\begin{equation}\label{Ieq}
 (t^2-n^2)v(t)-t(2t-1)v(t-1)+(1-c^2)t(t-1)v(t-2)=0\qquad(t\ge2)
\end{equation}
on the nonnegative integers. For $c>0$ the functions $J_n^c$ and $Y_n^c$ do the same for the equation with $1+c^2$ in place of $1-c^2$.
\end{thm}
\begin{proof}
Here is a direct check that also specifies the conventions in the formal proof. Put $z=1/w$ and let $U_{n,t}$ denote the $n$th derivative in $z$ of the ordinary degree-$t$ solution generated by $U_{0,0}=F$ and $U_{0,1}=zF-b$, where
\[
 F=a+\tfrac b2(\log|z+1|-\log|z-1|).
\]
Here $(a,b)=(1,0)$ gives the first kind and $(0,1)$ the second. The degree recurrence at order zero implies
\begin{align*}
 U_{n+1,t+1}&=zU_{n+1,t}+(t+1+n)U_{n,t},\\
 zU_{n+1,t+1}&=U_{n+1,t}+(t+1-n)U_{n,t+1}.
\end{align*}
Indeed, at $n=t=0$ these follow from $(z^2-1)F'=-b$. Differentiating the order-zero recurrence and substituting the two identities at $t$ proves them at $t+1$ for $n=0$. Differentiation then gives both for successive $n$. Eliminating $U_{n,t+1}$ between the first identity at $t+1$ and the second at $t$ proves \eqref{legrec} at order $n+1$ and degree $t+2$.

Multiply $U_{n,t}$ by $k d^n w^t t!/(t+n)!$. For the first kind take $k=1$ and $d=c/w$. For the second take $(k,d)=(1,-c/w)$ in \eqref{Kdef} and $(-2/\pi,c/w)$ in \eqref{Ydef}. By Theorem~\ref{legendre} these sequences solve the respective interior equations. For the first kind the first derivative identity gives $U_{n,t}=0$ for $t<n$ and $2^n n!U_{n,n}=(2n)!$ by induction. The scaled value at $n$ is $(c/2)^n$, and the row at $1$ vanishes, including for $n=0$.

Evaluation at $n+1,n+2$ is injective. Two consecutive zeros propagate forwards since $t>n$ and backwards since the last coefficient never vanishes for $t\ge2$. Hence the dimension is at most two. The second solution has nonzero residual at $1$ by Theorem~\ref{start}, proved independently below. The two solutions therefore form a basis. In particular the row at $1$ and the value at $n$ uniquely determine the first solution. The finite expansions for $I_n^c,J_n^c$ give these same data, proving the identification.
\end{proof}

\begin{thm}\label{start}
Let $\theta>0$ be given by $\cosh\theta=1/c$ in the case of $K_n^c$ and by $\sinh\theta=1/c$ in the case of $Y_n^c$. Then
\begin{equation}\label{K0}
 K_n^c(0)=\frac{\sinh n\theta}n,\qquad (1-n^2)K_n^c(1)-K_n^c(0)=-\sqrt{1-c^2}\,\cosh n\theta,
\end{equation}
where $\frac{\sinh n\theta}n$ means $\theta$ for $n=0$. With $e_n^\pm=\frac12\bigl(e^{n\theta}\pm(-1)^ne^{-n\theta}\bigr)$,
\begin{equation}\label{Y0}
 Y_n^c(0)=-\frac2\pi\,\frac{e_n^-}n,\qquad (1-n^2)Y_n^c(1)-Y_n^c(0)=\frac2\pi\sqrt{1+c^2}\;e_n^+,
\end{equation}
where $\frac{e_n^-}n$ means $\theta$ for $n=0$. The second formula in each line is the value of the left side of the equation at $t=1$. It is never zero.
\end{thm}
\begin{proof}
Let $w=\sqrt{1-c^2}$ and $z=1/w$, so that $\tanh\theta=w$ and $e^{2\theta}=\frac{z+1}{z-1}$. Then $Q_0(z)=\theta$, and for $n\ge1$ the $n$th derivative of $Q_0$ gives
\begin{equation}\label{Q0n}
 (-1)^nQ_0^n(z)=\frac{(n-1)!}2\Bigl[\Bigl(\frac{z+1}{z-1}\Bigr)^{n/2}-\Bigl(\frac{z-1}{z+1}\Bigr)^{n/2}\Bigr]=(n-1)!\,\sinh n\theta .
\end{equation}
Division by $n!$ gives $K_n^c(0)$. For $n=0$ we have $K_0^c(1)=wQ_1(z)=\theta-w$, and for $n=1$ the second formula reads $-\sinh\theta=-\tanh\theta\cosh\theta$. For $n\ge2$ differentiate $Q_1=zQ_0-1$ to obtain
\[
 (-1)^nQ_1^n(z)=(n-1)!\,z\sinh n\theta-n\,(n-2)!\,\sqrt{z^2-1}\,\sinh(n-1)\theta .
\]
Since $K_n^c(1)=(-1)^nwQ_1^n(z)/(n+1)!$ and $w\sqrt{z^2-1}=c=1/\cosh\theta$, this gives
\[
 (1-n^2)K_n^c(1)=-\frac{n-1}n\sinh n\theta+\frac{\sinh(n-1)\theta}{\cosh\theta}.
\]
Subtract $K_n^c(0)$ and use $\sinh(n-1)\theta=\sinh n\theta\cosh\theta-\cosh n\theta\sinh\theta$. The result is $-\cosh n\theta\tanh\theta$.

For $Y_n^c$ let $w=\sqrt{1+c^2}$ and $z=1/w$. Then $\tanh\theta=z$, $\Qf_0(z)=\theta$ and $\Qf_0^n(z)=(-1)^n(n-1)!\,e_n^-$ for $n\ge1$, which gives $Y_n^c(0)$. The cases $n=0$ and $n=1$ are again immediate. For $n\ge2$,
\[
 (-1)^n\Qf_1^n(z)=(n-1)!\,z\,e_n^-+n\,(n-2)!\,\sqrt{1-z^2}\;e_{n-1}^- ,
\]
and $w\sqrt{1-z^2}=c=1/\sinh\theta$. With $e_{n-1}^-=e_n^+\cosh\theta-e_n^-\sinh\theta$ the same steps lead to $\frac2\pi\coth\theta\;e_n^+$, and $\coth\theta=w$. Finally $\cosh n\theta>0$ and $e_n^+>0$, because $\theta>0$.
\end{proof}

\begin{prop}[Boundary rows]\label{boundaryrows}
Let $L$ be the left side of \eqref{boole} with $a=2n$ and $B$ the left side of \eqref{slavik}. For a sequence $v$ on the nonnegative integers define $u(x)=0$ for $0\le x<n$ and $u(n+t)=\fall{(n+t)}n v(t)$ for $t\ge0$. Then $Lu$ vanishes below $n$ and
\[
 (Lu)(n+t)=\fall{(n+t)}n(Bv)(t)\qquad(t\ge0),
\]
where terms with negative indices and zero coefficients are omitted. In particular the two boundary values are
\[
 (Lu)(n)=-n!\,n^2v(0),\qquad
 (Lu)(n+1)=(n+1)!\big[(1-n^2)v(1)-v(0)\big].
\]
\end{prop}
\begin{proof}
Write $A_t=\fall{(n+t)}n$ for $t\ge0$, and put $A_{-1}=A_{-2}=0$. The two identities $(t+n)A_{t-1}=tA_t$ and $(t+n-1)A_{t-2}=(t-1)A_{t-1}$ give the formula by substitution, including $t=0,1$. Below $n$ all contributing values vanish.
\end{proof}
For either basis in Theorem~\ref{second}, imposing row $1$ removes exactly the second-kind component by Theorem~\ref{start}. The surviving solution also satisfies row $0$, since it vanishes at zero for $n>0$. Thus the second-kind sequences solve the interior problem but their factorial lifts fail at $x=n+1$. This is a boundary obstruction even when $n=0$, in which case the factorial multiplier itself is one.

\begin{thm}\label{limit}
Let $x>0$, let $c\to0^+$ through real values and let $t\to\infty$ through integers so that $ct\to x$. Then $K_n^c(t)\to K_n(x)$ and $Y_n^c(t)\to Y_n(x)$.
\end{thm}
\begin{proof}
In the first case write $1/w=\cosh\xi$. Then $\tanh\xi=c$, so $t\xi\to x$ and $w^t=(1-c^2)^{t/2}\to1$. The function used in \cite[14.15.14]{DLMF} is Olver's normalized function. By \cite[14.3.10]{DLMF},
\[
 \mathbf Q_t^n(z)=\frac{(-1)^n}{\Gamma(t+n+1)}Q_t^n(z).
\]
After canceling the gamma factor and using $(\xi/\sinh\xi)^{1/2}\to1$, the function $(-1)^nQ_t^n(\cosh\xi)$ is asymptotic to $t^nK_n((t+\frac12)\xi)$, and $t!\,t^n/(t+n)!\to1$. In the second case write $1/w=\cos\xi$ with $\tan\xi=c$. For $t\ge n$ one has $\Qf_t^n=(-1)^n\frac{(t+n)!}{(t-n)!}\Qf_t^{-n}$, and \cite[14.15.12]{DLMF} gives $t^n\Qf_t^{-n}(\cos\xi)=-\frac\pi2Y_n((t+\frac12)\xi)+o(1)$. Here $t\xi\to x$, $w^t\to1$ and the envelope is bounded on a compact neighborhood of $x>0$. This additive estimate also covers a zero of $Y_n$. For fixed $n$ the remaining factors satisfy
\[
 \frac{t!}{(t-n)!}\,t^{-n}=\prod_{j=0}^{n-1}\left(1-\frac jt\right)\longrightarrow 1.
\]
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}crrrr@{}}
\toprule
$t$ & $K_0^c(t)$ & $K_1^c(t)$ & $Y_0^c(t)$ & $Y_1^c(t)$\\
\midrule
0 & 1.316958 & 1.732051 & $-0.919047$ & $-1.423525$\\
1 & 0.450932 & 0.536786 & $-0.207284$ & $-0.941524$\\
2 & 0.182540 & 0.207546 & 0.263478 & $-0.696778$\\
3 & 0.078766 & 0.087208 & 0.611867 & $-0.423779$\\
4 & 0.035163 & 0.038259 & 0.823756 & $-0.094277$\\
5 & 0.016033 & 0.017232 & 0.870894 & 0.264668\\
\bottomrule
\end{tabular}
\medskip
\caption{Functions of the second kind for $c=\frac12$.}
\end{table}

For $0<c<1$ the ratio $K_n^c(t)/I_n^c(t)$ tends to zero as $t\to\infty$, since $Q_t^n(z)$ is the recessive solution of the recurrence for $z>1$. In numerical work $K_n^c$ should therefore not be computed by running \eqref{Ieq} forward over a long range. The recurrence is stable for it in the other direction.

\section{The two kinds together}\label{pair}
A second solution is useful through its Casoratian with the first, and here that is elementary. Put $K_{-1}^c=K_1^c$, $I_{-1}^c=I_1^c$, $J_{-1}^c=-J_1^c$ and $Y_{-1}^c=-Y_1^c$, as for the classical functions, and $\Delta f(t)=f(t+1)-f(t)$.

\begin{thm}\label{casorati}
Let $n\ge0$ and $t\ge1$. With $w=\sqrt{1-c^2}$ and $0<c<1$,
\begin{equation}\label{casIK}
 I_n^c(t)K_n^c(t-1)-I_n^c(t-1)K_n^c(t)=\frac{t!\,(t-1)!}{(t-n)!\,(t+n)!}\,w^{2t-1}\qquad(t\ge n),
\end{equation}
and the left side is zero for $t<n$. With $w=\sqrt{1+c^2}$ and $c>0$ the same holds for $J_n^c$ and $Y_n^c$ if the right side is multiplied by $-\frac2\pi$.
\end{thm}
\begin{proof}
Call the left side $W(t)$. Equation \eqref{Ieq} gives $(t^2-n^2)W(t)=w^2t(t-1)W(t-1)$ for $t\ge2$, and the right side of \eqref{casIK} satisfies the same relation for $t>n$. It remains to compare one value. For $n=0$ we have $W(1)=K_0^c(0)-K_0^c(1)=w$ by Theorem~\ref{start} and its proof. Let $n\ge1$. The functions of the first kind vanish for $t<n$ and equal $(c/2)^n$ at $t=n$, so $W(t)=0$ for $t<n$ and $W(n)=(c/2)^nK_n^c(n-1)$. The function $y=d^nQ_{n-1}/dz^n$ satisfies $(1-z^2)y'=2nzy$, which is Legendre's equation differentiated $n-1$ times, and the leading term of $Q_{n-1}$ at infinity gives $y=(-1)^n2^{n-1}(n-1)!\,(z^2-1)^{-n}$. Since $z^2-1=c^2/w^2$ at $z=1/w$,
\[
 K_n^c(n-1)=\frac{(n-1)!^2}{(2n-1)!}\,2^{n-1}\,\frac{w^{2n-1}}{c^n},
\]
and $W(n)$ has the stated value. The $n$th derivatives of $Q_{n-1}$ and of $\Qf_{n-1}$ are the same rational function, because the two logarithms differ by a constant and $P_{n-1}$ has degree $n-1$. The second case follows with $1-z^2=c^2/w^2$.
\end{proof}

\begin{thm}\label{orders}
For $n\ge0$ and $t\ge1$ the functions of the second kind satisfy
\begin{align}
 t\,\Delta K_n^c(t-1)&=nK_n^c(t)-ct\,K_{n+1}^c(t-1)=-nK_n^c(t)-ct\,K_{n-1}^c(t-1),\label{Kup}\\
 t\,\Delta Y_n^c(t-1)&=nY_n^c(t)-ct\,Y_{n+1}^c(t-1)=-nY_n^c(t)+ct\,Y_{n-1}^c(t-1).\label{Yup}
\end{align}
In particular $\Delta K_n^c=-\frac c2\bigl(K_{n-1}^c+K_{n+1}^c\bigr)$ and $\Delta Y_n^c=\frac c2\bigl(Y_{n-1}^c-Y_{n+1}^c\bigr)$ on the nonnegative integers.
\end{thm}
\begin{proof}
Write $Q_t^{(n)}$ for the $n$th derivative of $Q_t$. Differentiating $Q_t'-zQ_{t-1}'=tQ_{t-1}$ gives, for $n\ge1$,
\[
 Q_t^{(n)}-zQ_{t-1}^{(n)}=(t+n-1)\,Q_{t-1}^{(n-1)},
\]
and Legendre's equation for $Q_{t-1}$, differentiated $n-1$ times, turns this into
\[
 (t-n)Q_t^{(n)}-(t+n)zQ_{t-1}^{(n)}=(z^2-1)\,Q_{t-1}^{(n+1)},
\]
which for $n=0$ is the classical formula for $Q_{t-1}'$. Put $z=1/w$, insert \eqref{Kdef} and use $\sqrt{z^2-1}=c/w$. The second identity becomes the first equation in \eqref{Kup}, and the first becomes the second. The functions $\Qf_t$ satisfy the same two identities on $(-1,1)$, where $\sqrt{1-z^2}=c/w$ changes one sign. For $n=0$ the second equation in each line repeats the first. Adding the two expressions gives the last statement.
\end{proof}

These are the relations that $J_n^c$ and $I_n^c$ satisfy, with the changes of sign familiar from the classical functions \cite[\S2]{S}. Cuchta and Slav\'ik define Bessel functions on time scales by the system $\Delta u_n=\frac c2(u_{n-1}\mp u_{n+1})$ with $u_n(0)=0$ for $n\ne0$ and $u_0(0)=1$ \cite{CS}. By Theorem~\ref{orders} the sequence $(Y_n^c)_{n\in\Z}$, with $Y_{-n}^c=(-1)^nY_n^c$, is a solution of the same evolution equations on $\Z$, with the initial values \eqref{Y0}.

For $0<c<1$ the two kinds separate the solutions by growth. The behaviour of $P_t^n$ and $Q_t^n$ for large $t$ \cite[14.15.13, 14.15.14]{DLMF} gives
\begin{equation}\label{growth}
 I_n^c(t)\sim\frac{(1+c)^{t+1/2}}{\sqrt{2\pi ct}},\qquad K_n^c(t)\sim\sqrt{\frac{\pi}{2ct}}\,(1-c)^{t+1/2}\qquad(t\to\infty),
\end{equation}
the discrete form of $I_n(x)\sim e^x/\sqrt{2\pi x}$ and $K_n(x)\sim\sqrt{\pi/2x}\,e^{-x}$. As in the continuous theory, the function of the second kind is what the exterior problem needs.

\begin{thm}\label{exterior}
Let $0<c<1$ and let $T\ge n\ge0$ be integers. For every bounded function $g$ on $t\ge T+2$ and every number $\alpha$ there is exactly one bounded function $v$ on $t\ge T$ with $v(T)=\alpha$ and
\begin{equation}\label{forced}
 (t^2-n^2)v(t)-t(2t-1)v(t-1)+(1-c^2)t(t-1)v(t-2)=g(t)\qquad(t\ge T+2).
\end{equation}
It is
\begin{equation}\label{green}
 v(t)=\beta K_n^c(t)-\sum_{s=T+2}^\infty\frac{I_n^c(\min(t,s-1))\,K_n^c(\max(t,s-1))}{D(s)}\,g(s),
\end{equation}
where $D(s)=\frac{s!\,(s-1)!}{(s-n-1)!\,(s+n-1)!}\,w^{2s-1}$ with $w=\sqrt{1-c^2}$, and $\beta$ is determined by $v(T)=\alpha$. If $g=0$, then $v=\alpha K_n^c/K_n^c(T)$. The sum following the minus sign in \eqref{green} is $O(t^{-2})$ and is nonnegative for $g\ge0$.
\end{thm}
\begin{proof}
Here $D(s)=(s^2-n^2)W(s)$ with $W$ the left side of \eqref{casIK}, and $D(s)>0$ for $s\ge T+2$. Write $v=A(t)I_n^c+B(t)K_n^c$ and require $v(t-1)=A(t)I_n^c(t-1)+B(t)K_n^c(t-1)$. Then \eqref{forced} becomes $A(t)-A(t-1)=g(t)K_n^c(t-1)/D(t)$ and $B(t)-B(t-1)=-g(t)I_n^c(t-1)/D(t)$. By \eqref{growth} and $D(s)\sim s\,w^{2s-1}$ the sum of the increments of $A$ converges. Choosing $A\to0$ gives \eqref{green}. Equivalently, for a unit source at $s$, the negative product divided by $D(s)$ agrees with a multiple of $I$ up to $s-1$ and a multiple of $K$ from $s-1$ onward. At $s$ the jump contributes $(s^2-n^2)W(s)/D(s)=1$. The two expressions agree at $s-1$, so every other row is homogeneous. The terms with $s>t$ are bounded by a constant times
\[
 t^{-1/2}(1+c)^t\sum_{s>t}s^{-3/2}(1+c)^{-s}=O(t^{-2}),
\]
and those with $s\le t$ by a constant times $t^{-1/2}(1-c)^t\sum_{s\le t}s^{-3/2}(1-c)^{-s}=O(t^{-2})$. For the last estimate split at $s=t/2$. Below the split the exponential dominates any power, and above it one may bound $s^{-3/2}$ by $(2/t)^{3/2}$ and sum a geometric progression. Positivity of the summands for nonnegative data follows from the factorial series for $I$ on $t\ge n$ and \eqref{moments}. The difference of two bounded solutions solves the homogeneous equation. Its solutions on $t\ge T$ form a space of dimension two with the basis $I_n^c,K_n^c$, because $W(T+1)\ne0$ and the leading coefficient does not vanish for $t\ge T+2$. By \eqref{growth} the bounded ones are the multiples of $K_n^c$, and $K_n^c(T)>0$ by the independent integral formula \eqref{moments} below.
\end{proof}

For the oscillatory pair $J_n^c,Y_n^c$, the phase increment tends to a constant.

\begin{thm}\label{wave}
Let $c>0$.
\begin{enumerate}
\item[(a)] With $w=\sqrt{1+c^2}$ and $\xi=\arctan c$, as $t\to\infty$,
\[
 J_n^c(t)+iY_n^c(t)=\sqrt{\frac2{\pi ct}}\;w^{t+1/2}\exp\Bigl(i\bigl((t+\tfrac12)\xi-\tfrac{n\pi}2-\tfrac\pi4\bigr)\Bigr)\bigl(1+O(t^{-1})\bigr).
\]
\item[(b)] The functions $u(x,t)=J_{2|x|}^{2c}(t)$ and $u(x,t)=Y_{2|x|}^{2c}(t)$ both satisfy the discrete wave equation
\begin{equation}\label{waveeq}
 u(x,t+2)-2u(x,t+1)+u(x,t)=c^2\bigl(u(x+1,t)-2u(x,t)+u(x-1,t)\bigr)
\end{equation}
for all $x\in\Z$ and $t\ge0$. If $0<c<\frac12$, then $u(x,t)=(-1)^xK_{2|x|}^{2c}(t)$ satisfies \eqref{waveeq} with $-c^2$ in place of $c^2$, and for each $x$ it decays like $t^{-1/2}(1-2c)^t$.
\end{enumerate}
\end{thm}
\begin{proof}
(a) Here $\cos\xi=1/w$ and $\sin\xi=c/w$. As in the proof of Theorem~\ref{limit}, for $t\ge n$
\[
 J_n^c(t)=\frac{t!}{(t-n)!}\,w^t\,\Pf_t^{-n}(\cos\xi),\qquad Y_n^c(t)=-\frac2\pi\,\frac{t!}{(t-n)!}\,w^t\,\Qf_t^{-n}(\cos\xi).
\]
By \cite[14.15.11--12]{DLMF} the products of $t^n$ with $\Pf_t^{-n}(\cos\xi)$ and $-\frac2\pi\Qf_t^{-n}(\cos\xi)$ are $(\xi/\sin\xi)^{1/2}$ times $J_n((t+\frac12)\xi)$ and $Y_n((t+\frac12)\xi)$, with errors $O(1/t)$ relative to the envelope. Now $\xi$ is fixed, and $J_n(x)+iY_n(x)=(2/\pi x)^{1/2}e^{i(x-n\pi/2-\pi/4)}(1+O(1/x))$ gives the result.

(b) Let $Z_n$ be $J_n^{2c}$ or $Y_n^{2c}$. Applying $\Delta Z_n=c(Z_{n-1}-Z_{n+1})$ twice gives $\Delta^2Z_n=c^2(Z_{n-2}-2Z_n+Z_{n+2})$ for all $n\in\Z$, where $Z_{-n}=(-1)^nZ_n$. Set $n=2x$. For $K$ the sign of the middle term changes, and the factor $(-1)^x$ restores it at the cost of the sign of $c^2$. The decay is \eqref{growth}.
\end{proof}

The first function in (b) is Slav\'ik's fundamental solution, which starts from a unit pulse at $x=0$ \cite[Thm.~3.1]{S}. The second starts from the data \eqref{Y0}, which grow with $|x|$ like $e^{2|x|\theta}/|x|$, where $\sinh\theta=1/(2c)$. It solves the wave equation but not a problem with bounded data, and we claim no more for it. Part (a) justifies the name discrete Hankel function for $J_n^c+iY_n^c$: for each order the phase increment tends to $\xi$ modulo $2\pi$ as $t\to\infty$. The growth of $w^t$ belongs to the scheme, since \eqref{waveeq} multiplies the mode $e^{ikx}$ by $1\pm2ic\sin\frac k2$ at each step, a factor of modulus greater than $1$ unless $k$ is a multiple of $2\pi$.

\section{Backward differences}\label{back}
Ba\v{s}i\'c, Smajlovi\'c and \v{S}abanac also discretise Bessel's equation with backward differences \cite[(1.5)]{BSS}. In our notation their modified equation is
\begin{equation}\label{backeq}
 t(t+1)(1-c^2)y(t+2)-t(2t+1)y(t+1)+(t^2-n^2)y(t)=0,
\end{equation}
which is \eqref{Ieq} at $-t$. Their solution is
\[
 \bar I_n^c(t)=\frac{(c/2)^n}{n!}\,\frac{\Gamma(t+n)}{\Gamma(t)}\;{}_2F_1\Bigl(\frac{n+t}2,\frac{n+t+1}2;n+1;c^2\Bigr),
\]
and termwise integration identifies it as the transform \eqref{T} of $I_n(-cx)$ at $x=-t$. The transform of $K_n(-cx)$ is therefore the natural companion:
\begin{equation}\label{Kbar}
 \bar K_n^c(t)=\frac1{\Gamma(t)}\int_0^\infty s^{t-1}e^{-s}K_n(cs)\,ds=\int_0^\infty\frac{\cosh nu}{(1+c\cosh u)^t}\,du\qquad(t>n).
\end{equation}
The second form follows from $K_n(cs)=\int_0^\infty e^{-cs\cosh u}\cosh nu\,du$. It is the classical integral with $e^{-x\cosh u}$ replaced by the backward discrete exponential $(1+c\cosh u)^{-t}$.

\begin{thm}\label{backward}
Let $n\ge0$ and $0<c<1$.
\begin{enumerate}
\item[(a)] $\bar I_n^c$ and $\bar K_n^c$ form a basis of the solutions of \eqref{backeq} on the integers $t>n$. The function $\bar K_n^c$ is positive, satisfies
\[
 \bar K_n^c(t)^2\le\bar K_n^c(t-1)\,\bar K_n^c(t+1),\qquad
 \bar K_n^c(t)-\bar K_n^c(t-1)=-\tfrac c2\bigl(\bar K_{n-1}^c(t)+\bar K_{n+1}^c(t)\bigr)\qquad(t>n+1),
\]
and tends to $K_n(x)$ when $c\to0$ and $ct\to x>0$.
\item[(b)] Let $n\ge1$. On $t\ge1$ the solutions of \eqref{backeq} form a space of dimension two spanned by $\bar I_n^c$ and the function $E_n$ that vanishes for $t>n$ and is given for $1\le t\le n$ by
\[
 E_n(t)=\frac12\sum_{0\le 2k\le n-t}\frac{(-1)^{k+n-t}\,(n-k-1)!}{k!\,(t-1)!\,(n-2k-t)!}\Bigl(\frac c2\Bigr)^{2k-n}.
\]
The values of $\bar K_n^c$ on $t>n$ extend to no solution on $t\ge1$. At $t=n$ the coefficient of $y(n)$ vanishes and they give the left side of \eqref{backeq} the value $-n(2/c)^n$.
\item[(c)] For integers $t\ge n$,
\begin{equation}\label{reflect}
 K_n^c(t)=\frac{t!^2\,(1-c^2)^{t+1/2}}{(t-n)!\,(t+n)!}\;\bar K_n^c(t+1).
\end{equation}
\end{enumerate}
\end{thm}
\begin{proof}
(a) The integral converges for $t>n$, and the boundary terms in the proof of \eqref{inter} vanish there because $s^tK_n(cs)\to0$ as $s\to0$. So $\bar K_n^c$ is a solution for $t>n$, where any two consecutive values determine the rest. It is bounded, while $\bar I_n^c$ grows like $t^{-1/2}(1-c)^{-t}$, so the two are independent. The inequality is that of Cauchy and Schwarz, the recurrence follows from $c\cosh u\cosh nu=\frac c2(\cosh(n-1)u+\cosh(n+1)u)$, and the limit from $(1+c\cosh u)^{-t}\to e^{-x\cosh u}$. For domination take an integer $m>n$. Eventually $t\ge m$ and $ct\ge x/2$. Bernoulli's inequality gives $(1+c\cosh u)^t\ge(1+x\cosh u/(2m))^m$, which supplies an integrable majorant after multiplication of the reciprocal by $\cosh(nu)$.

(b) For $t\ge1$ the coefficient of $y(t+2)$ is not zero, so $y(1)$ and $y(2)$ determine a solution and may be chosen at will. Near $s=0$ the function $K_n(cs)$ is the sum of $\frac12\sum_{k<n}(-1)^k\frac{(n-k-1)!}{k!}(\frac{cs}2)^{2k-n}$ and of terms of order $s^{n}\log s$ and higher. Splitting the first integral in \eqref{Kbar} at $s=1$ therefore continues $\bar K_n^c$ meromorphically to $\operatorname{Re}t>-n$, with the same principal parts as $\tfrac12\sum_{0\le k<n}(-1)^k\frac{(n-k-1)!}{k!}(\frac c2)^{2k-n}\,\Gamma(t+2k-n)/\Gamma(t)$. Its possible poles at positive integers are simple and lie at $t=1,\ldots,n$. Their residues are the numbers $E_n(t)$. The continued function still satisfies \eqref{backeq}. Taking residues at each integer $t\ge1$ shows that $E_n$ satisfies it too. Since $E_n(n)=\frac12(2/c)^n$ and $\bar I_n^c(t)>0$ for $t>n$, the two solutions are independent. As $t\to n$ the last term of \eqref{backeq} tends to $2nE_n(n)=n(2/c)^n$, so the other two have the sum $-n(2/c)^n$ at $t=n$.

(c) Let $R(t)$ be the right side of \eqref{reflect} for $t\ge n$. Written for $R$, equation \eqref{backeq} at $t-1$ becomes, after multiplication by a factor that is not zero, equation \eqref{Ieq} at $t$ for $t\ge n+2$. Laplace's method applied to \eqref{Kbar} gives $\bar K_n^c(t+1)\sim(1+c)^{-t-1/2}(\pi/2ct)^{1/2}$, so $R(t)\sim(\pi/2ct)^{1/2}(1-c)^{t+1/2}$. The bounded solutions of \eqref{Ieq} on $t\ge n$ are the multiples of $K_n^c$, as shown in the proof of Theorem~\ref{exterior}, and by \eqref{growth} the factor is $1$.
\end{proof}

Formula \eqref{reflect} is a form of Heine's integral for $Q_t^n$. Legendre's equation is invariant under the change of degree $t\mapsto-t-1$ because $t(t+1)$ is unchanged. Formula \eqref{reflect} exhibits this symmetry and proves positivity for $t\ge n$. The factorial ratio in \eqref{reflect} is log-concave for $n>0$, so the log-convexity of $\bar K_n^c$ alone does not imply that of $K_n^c$.

\smallskip\noindent\textbf{A positive moment representation.}
In fact $K_n^c(t)$ is positive for every $t\ge0$ and strictly log-convex for $t\ge1$. Put $w=\sqrt{1-c^2}$ and $z=1/w>1$. Then
\begin{equation}\label{moments}
 K_n^c(t)=\frac{(z^2-1)^{n/2}}{2}
 \int_{-1}^1\left(\frac{w(1-y^2)}{2(z-y)}\right)^t\frac{dy}{(z-y)^{n+1}}.
\end{equation}
Indeed, $Q_t(z)=\frac12\int_{-1}^1 P_t(y)/(z-y)\,dy$. To see this directly, the first two integrals give $Q_0,Q_1$ and the Legendre recurrence gives all later terms since $\int_{-1}^1 P_t(y)\,dy=0$ for $t>0$. Insert Rodrigues' formula and integrate by parts $t$ times. Every boundary term vanishes since $(y^2-1)^t$ has a zero of order $t$ at each endpoint. This gives
\[
 Q_t(z)=2^{-t-1}\int_{-1}^1 (1-y^2)^t(z-y)^{-t-1}\,dy .
\]
Differentiate $n$ times at fixed $t$ before inserting the factors in \eqref{Kdef}. The derivatives are uniformly bounded on compact subintervals of $z>1$, and the factor $(-1)^n(t+n)!/t!$ cancels. This proves \eqref{moments}. Cauchy--Schwarz applied to the powers $(t-1)/2$ and $(t+1)/2$ of the positive base on the open interval gives
\[
 K_n^c(t)^2<K_n^c(t-1)K_n^c(t+1).
\]
Equality is impossible because the base is nonconstant. Its maximum, attained at $y=z-\sqrt{z^2-1}$, is $1-c$. Thus the ratios $K_n^c(t+1)/K_n^c(t)$ increase strictly to $1-c$ by \eqref{growth}.

\smallskip\noindent\textbf{The boundary.} Part (b) is Boole's lost constant in a second setting. If the backward equation is imposed at $t=n$, the solution of the second kind is excluded and a solution of finite support takes its place in the count. The transform of $Y_n(-cx)$ gives in the same way a companion $\overline{Y}_n^c$ to the function $\overline{J}_n^c$ of \cite{BSS} for $t>n$ and every $c>0$.

\section{Relation to earlier work, and verification}
Abramov and Petkov\v{s}ek \cite{AP} use finite matrices for first-order equations on $\Z$. Milne-Thomson \cite[\S14.22]{MT} treats exceptional roots by differentiation. Particularly close to Theorem~\ref{transfer} are the Newton transformation and its injectivity in Chiang, Ching and Lin \cite[Theorems 5.1--5.2, Remark 5.4]{CCL}. Their construction acts on entire functions under growth conditions and uses a contour integral. Our use of a real ray allows singularities at the endpoint, including logarithms. Injectivity here needs only the sampled tail, and the dimension argument gives surjectivity onto that tail. We claim no priority for the transform principle.

In their discussion, Chiang, Ching and Lin \cite[p.~77]{CCL} trace ideas behind $D$-modules to Boole's 1844 memoir. They also treat the difference Bessel functions of Bohner and Cuchta. Cheng, Chiang and Ching \cite[p.~64]{CCC} describe how Boole used the same formal operators for differential and difference equations, without discussing the count of constants. The two Newton series in \cite[Appendix B, (B.3)--(B.4)]{CCL} address orders $\nu$ and $-\nu$, with independence stated for $2\nu\notin\Z$. The first-kind Legendre representation is also present in \cite{BSS}. Gerg\"un et al.\ \cite[p.~2 and Definition 4.11]{G} observe that earlier work appears to leave discrete and $q$-discrete functions of the second kind untreated. They construct a second kind on an $\alpha$-time scale. Their logarithmic construction uses $h/(1-q)$, which is undefined at the additive specialization $q=1$ for nonzero step $h$ (their $q$ is unrelated to ours). This does not rule out a renormalized limit. The specific comparison proposed here is the normalized pair on $t\ge0$ for the rows $t\ge2$, its defect at $1$ and its continuous limit. Our search found no earlier treatment of this combination. The functions themselves are classical Legendre functions with a change of scale.

In the five papers \cite{BC,S,BSS,CS,G} we found no discussion of Boole's lost constant or of the second-kind pair with these boundary values on the additive integer lattice. Pearson \cite{Pe} and Boyer \cite{Bo} studied other discretisations, known to us through \cite{BC}. Our priority search is incomplete. The contribution we emphasise is the connection between the boundary rows, the two normalised solutions and their applications.

\smallskip\noindent\textbf{Verification.}
The Lean 4.28.0 proofs start from the real logarithm and the order-zero degree recurrence. They establish the derivative identities, the scaled interior equations, uniqueness of expansion, the first-kind normalization and the factorial lift. For the endpoint calculation put $p=-d/(z-1)$ and $r=-d/(z+1)$. Lean obtains
\[
 n v(0)=\tfrac{k}{2}(p^n-r^n),\qquad
 (1-n^2)v(1)-v(0)=-\tfrac{kw}{2}(p^n+r^n).
\]
It proves nonvanishing directly from $|p|>|r|$ for $n>0$ and checks order zero separately. For $d^2=\sigma(z^2-1)$, $|\sigma|=1$, $p>0$, it gives $p=e^\theta$, $r=\sigma e^{-\theta}$ with $\theta=\tfrac12\log|(z+1)/(z-1)|$. Here $\sigma=1$ for $K$ and $-1$ for $Y$.

The archive also verifies the factorial and exponential scaling limits, the Casoratian recurrence and its finite product, the rank calculation, rational splitting and the dimension argument given a linear injection. The classical special-function identifications, the differential and integral analysis, the continuation and the special-function asymptotics remain paper arguments. For \mbox{Theorems~\ref{casorati}--\ref{backward}}, \texttt{Applications.lean} checks the Casoratian step, order-to-wave identities, the boundary contradiction, the reflection substitution and the moment inequality given positivity on squares. The files \texttt{Green.lean} and \texttt{Exterior.lean} prove the unit-source identity and superposition for summable rows, and existence and uniqueness for real data assuming the fundamental solutions, nonvanishing determinants, growth and boundedness estimates specified in the proof map. The integral representation, strictness, special-function estimates and convergence of the Green series are proved here on paper. \leanarchive

\par\vbox\bgroup
\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\egroup

\end{document}